\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=24.75cm,centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Differential inequalities for isoperimetric profiles in collapsed RCD spaces},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}

\title{Differential inequalities for isoperimetric profiles in collapsed RCD spaces}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
     \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
     \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\subjclass[2020]{Primary 49Q20; Secondary 53C23, 58J35}
\keywords{isoperimetric profile, Ricci curvature, heat flow, reference measure}
\newcommand{\RCD}{\mathrm{RCD}}
\newcommand{\J}{\mathcal J}
\newcommand{\D}{\mathcal T}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\one}{\mathbf1}
\newcommand{\dd}{\,\mathrm d}
\begin{document}
\begin{abstract}
We prove a sharp differential comparison for the isoperimetric profile of a finite-dimensional $\RCD(K,N)$ space, with respect to its given reference measure and without a noncollapse assumption. Its power $I^{N/(N-1)}$ satisfies the usual distributional comparison wherever the prescribed right side is locally integrable; a separate estimate for $I^2/2$ holds even when that negative power is nowhere integrable. Weighted lines attain the sharp slope bound and exhibit the obstruction to a finite distributional right side.
\end{abstract}
\maketitle
\section{Introduction}
The isoperimetric profile of a metric measure space assigns to each admissible volume the least perimeter needed to enclose that volume. In spaces with a Ricci curvature lower bound, sharp differential inequalities for this function express geometrically how the perimeter of optimal regions must change as volume varies. They refine comparison at a single volume and provide local concavity information. In the classical smooth setting, second variation and normal deformations of isoperimetric regions are important tools; for compact smooth weighted manifolds the analogous comparison is discussed in Pozzetta's survey \cite{Poz}. Antonelli, Pasqualetto, Pozzetta and Semola \cite{APPS} developed sharp comparisons for noncollapsed spaces with lower Ricci curvature. The version in \cite[Theorem~3.1]{Poz} uses the Hausdorff reference measure and a uniform lower bound on the mass of unit balls. In Question~3.2 Pozzetta asks which hypotheses permit the differential comparison to extend to collapsed spaces.

Two difficulties arise when the given reference measure need not agree with Hausdorff measure and unit-ball masses can approach zero: minimizers may fail to exist because mass can escape, and the dimension used in curvature comparison need not coincide with the local dimension of the tangent module. We work directly with the given measure $m$, allowing both collapse and infinite total mass. The proof uses confined minimization and heat-flow variations, so the relevant dimensional correction is the trace term in Han's Bochner inequality rather than ambient noncollapsed regularity. A separate issue is the possible vanishing of the profile: its negative power in the usual distributional formulation may cease to be locally integrable. We give a quadratic comparison which remains meaningful in this case and identify the exact integrability requirement for the power formulation.

Let $(X,d,m)$ be a nonsingleton, full-support $\RCD(K,N)$ space, $K\in\mathbb R$, $2\le N<\infty$, with $N$ not necessarily an integer. Write $P(E;U)=|D\one_E|(U)$, $P(E)=P(E;X)$ and
\[
 V=(0,m(X)),\quad I(v)=\inf\{P(E):m(E)=v\},\quad p=N/(N-1).
\]
The ordinary distribution associated with a function always means integration against a locally integrable function.
\begin{theorem}\label{thm}
The profile $I$ is locally Lipschitz, locally semiconcave on $\{I>0\}$, and, for every $C^2$ function $\varphi$ touching it from below at $v\in V$,
\[
 -I(v)\varphi''(v)\ge K+\varphi'(v)^2/(N-1).
\]
Throughout $V$ one has the distributional bound $(I^2/2)''\le-K+(N-2)|I'|^2/(N-1)$. If $\inf_x m(B_1(x))=0$, then $K\le0$ and $I$ is globally Lipschitz with constant at most $\sqrt{-(N-1)K}$.
\end{theorem}
\begin{corollary}\label{power}
Write $\psi=I^p$. Then $\psi''\le-Kp\,I^{p-2}$ in distributions on $\{I>0\}$. The same holds on $V$ for $K\ge0$ or $N=2$, interpreting a zeroth power as one and the right side for $K=0$ as zero. For $K<0$, $N>2$, it holds on $V$ as an ordinary function-distribution comparison precisely when $I^{p-2}\in L^1_{\rm loc}(V)$. Without integrability the inequality on nonnegative tests still holds with the extended integral on the right.
\end{corollary}
In particular, finite total mass, uniformly positive unit-ball mass or positivity of $I$ at every interior volume suffices. The necessity refers to interpreting $-Kp\,I^{p-2}$ as a locally integrable function defining an ordinary distribution on $V$.

Section~\ref{sec:vol} establishes volume corrections, a relative perimeter estimate and the slope bound from small unit balls. Section~\ref{sec:confine} constructs confined minimizers and controls their boundary potential. Section~\ref{sec:gauss} determines Gaussian asymptotics for the volumes of heat-flow levels; Section~\ref{sec:diss} estimates the transverse Hessian trace in the heat dissipation. In Section~\ref{sec:contact} these estimates yield the contact inequality, after which we remove the potential and prove the distributional statements, including the behavior at zeros. Section~\ref{sec:lines} presents weighted lines attaining the slope bound and illustrating the negative-power obstruction.

\section{Volume corrections and small unit balls}\label{sec:vol}
We begin by recording the analytic properties of $\RCD(K,N)$ spaces used in the proof. Local doubling, Bishop--Gromov comparison, local weak $(1,1)$ Poincar\'e, distance Laplacian comparison and the BV coarea and compactness theorems hold. We use the ball deformation estimate of \cite[Theorem 1.1]{APP}; on bounded radii the corresponding constants depend only on radius, $K,N$. Positive-radius spheres are $m$-null; the volume of balls is locally Lipschitz as a function of the positive radius. Each interior volume is realized by a ball of finite perimeter: radius continuity gives the volume and coarea followed by lower semicontinuity along good radii gives finite perimeter also at the specified radius.
Since $X$ is nonsingleton, the volume of $B_s(x)$ is $O_x(s)$ as $s\downarrow0$: for any $y\ne x$ it is contained in an annulus about $y$ of radii $d(y,x)\pm s$, and Bishop--Gromov comparison makes the radial volume function locally Lipschitz at that positive radius. In particular $m$ is nonatomic.
\begin{lemma}[Volume correction and small-ball estimates]\label{lem:vol}
The profile can be computed using bounded competitors and the relative bound \eqref{rel} holds. If unit-ball masses have a uniform positive lower bound, $I$ is bounded away from zero on compact subintervals of $V$. Otherwise $K\le0$ and $I$ satisfies the global slope bound in Theorem~\ref{thm}.
\end{lemma}
\begin{proof}

The infimum defining $I$ is unchanged on restriction to bounded competitors. Intersect a finite-volume finite-perimeter competitor with expanding balls at coarea-good radii at which the lost volume tends to zero and the added perimeter tends to zero (the radial volume derivative is nonnegative and integrable at infinity). Write $\delta_i$ for the lost volume, choose a density-one point $x$ of the competitor and choose $R$ for which $B_R(x)$ contains a positive mass of its complement. The truncations agree with the original on that ball for large $i$. For positive $\delta_i$, continuity of $s\mapsto m(B_s(x)\setminus E)$ on $[0,R]$, by null spheres and non-atomicity, and the positive missing-phase mass at $R$ yield $s_i\in(0,R]$ with $m(B_{s_i}(x)\setminus E)=\delta_i$. Adjoining the ball restores the required volume once the truncated set agrees with $E$ there, and by \cite[Theorem~1.1]{APP} adds perimeter at most $C\delta_i/s_i$. This tends to zero along subsequences with $s_i$ bounded below. Along $s_i\to0$, the annular bound above gives $m(B_{s_i}(x))=O_x(s_i)$, and the density-one condition gives $\delta_i=o(m(B_{s_i}(x)))=o(s_i)$. Thus the perimeter error vanishes in either case; zero shortages need no correction.

For $r\le1$ the local relative bound, uniformly in the center, is
\begin{equation}\label{rel}
 \left(\frac{\min(m(F\cap B_r),m(B_r\setminus F))}{m(B_r)}\right)^{1-1/N}
 \le C\frac{rP(F;B_{\Lambda r})}{m(B_r)}.
\end{equation}
Choose the smaller phase $G$ in $B_r$. If it has at least $m(B_r)/4$ mass in $B_{3r}$, both phases there have a fixed fraction by doubling and the BV Poincar\'e inequality suffices. Otherwise for each density-one point $y\in G\cap B_r$ its fraction in $B_{2r}(y)$ is less than $1/4$, since this ball contains $B_r$. Choose a ball $B_s(y)$, $s\le2r$, where each phase occupies half. Select disjoint Poincar\'e dilates $B_{\lambda s}(y)$ whose fivefold enlargements cover the density points. Poincar\'e gives
\[
 P(F;B_{\lambda s}(y))\ge c m(B_s(y))/s
 \ge c' r^{-1} m(B_r)^{1/N} m(B_s(y))^{1-1/N},
\]
using $m(B_s(y))\ge c(s/r)^N m(B_r)$. Sum, use subadditivity of the power and doubling to bound the mass of the enlarged cover. This proves \eqref{rel}.

If unit balls have mass bounded below, $I$ has a uniform positive lower bound on every compact $J\subset V$. Otherwise a sequence of almost minimizers with volumes in $J$ would have perimeter tending to zero. For finite total mass local BV compactness yields global convergence in $L^1$, by exhaustion and finiteness of the measure; the limit cannot be constant yet has zero perimeter, contrary to Poincar\'e and connectedness. For infinite total mass, Poincar\'e on unit balls bounds the smaller phase in each by $CP(E_i)$, uniformly. For large $i$ the smaller phase cannot switch as the center moves, by continuity of the ball volumes and the uniform lower ball mass. It must be $E_i$ since infinitely many disjoint unit balls exist and $m(E_i)$ stays bounded. Cover by unit balls on a maximal separated net; their fixed dilates have bounded overlap. Summing the local bound now gives $m(E_i)\le CP(E_i)$, impossible.

Suppose instead that unit-ball masses have infimum zero. Positive $K$ gives compactness and so is impossible. Write $r=d(x,\cdot)$; on $r>R$, $\boldsymbol\Delta r\le c_R m$, where $c_R=h\coth(Rh/(N-1))$, $h=\sqrt{-(N-1)K}$, and $c_R=(N-1)/R$ for $K=0$. Write $A_s(B)=(d/ds)m(B\cap\{r<s\})$. Testing the weak comparison with nonnegative radial cutoffs times strict local BV approximations of $\one_B$, $B=E$ or $E^c$, yields for almost all $R<a<b$
\[
 A_b(B)-A_a(B)\le P(E;\{a<r<b\})+c_Rm(B\cap\{a<r<b\}).
\]
Indeed $-\int_B\eta'(r)\dd m\le\int\eta(r)\dd P_E+c_R\int_B\eta(r)\dd m$ follows by $|\nabla r|=1$ and weak convergence of slope measures. Approximate the annulus indicator, avoiding the countably many spheres charged by $P_E$. Removing $E$ inside this annulus or filling its complement therein costs at most $-P(E;\{a<r<b\})+A_a(B)+A_b(B)$ in extra perimeter by the BV product rule. For fixed $R$, comparison supplies centers with $m(B_{R+1})\to0$ and radii $R<a<R+1$ with $A_a(X)\to0$. Choose $b$ to achieve the required volume difference; for exceptional radii approximate by good ones and use lower semicontinuity. Such a radius exists as the part of the required phase inside $B_a$ tends to zero and both target volumes are interior. The additional cost is bounded by $2A_a(X)+c_R|v-w|$. Reverse the roles of the volumes and let $R\to\infty$ to obtain the asserted Lipschitz constant.
\end{proof}
\section{Confining potentials and the geometry of contact sets}\label{sec:confine}
The bounded competitors in Lemma~\ref{lem:vol} allow a perturbation by a small radial potential that restores compactness. We record the geometric and boundary estimates used when this confinement is removed.
\begin{proposition}[Confined minimizers]\label{prop:confine}
For $q=\lambda d(o,\cdot)$, $\lambda>0$, the constrained profiles $I_q$ defined below are finite, lower semicontinuous and attained. Minimizers of their lower contact tests at interior volumes, with positive perimeter, admit bounded representatives with tube bound \eqref{tube}. Once continuity of $I$ is known, a strict lower contact at $v_*$ gives the vanishing boundary potential estimate \eqref{qsmall}.
\end{proposition}
\begin{proof}
Put $q=\lambda d(o,\cdot)$, $\lambda>0$, and $I_q(v)=\inf_{m(F)=v}(P(F)+\int_Fq\dd m)$. Bounded competitors imply finiteness and $I_q(v)\downarrow I(v)$ as $\lambda\downarrow0$. A cost bound bounds mass outside $B_R(o)$ by $C/(\lambda R)$; local BV compactness gives global $L^1$ precompactness. Lower semicontinuity of both summands proves attainment and lower semicontinuity in $v$.

Let $E$ minimize $P(F)+\int_Fq\dd m-\varphi(m(F))$ subject to $m(F)\in J$, a closed compact subinterval of $V$, and suppose $v=m(E)$ lies in its interior. Write $A=P(E)>0$, $v_q=\int_E q\dd m$, $P_E=|D\one_E|$, $L=\sup_J|\varphi'|$. To see that $E$ has a bounded representative, first consider $f(s)=m(E\cap B_s(x))$. If removing this part is admissible, radial slicing gives
\[
 P(E;B_s(x))+\int_{E\cap B_s(x)}q\dd m\le f'(s)+L f(s),
 \qquad P(E\cap B_s(x))\le2f'(s)+Lf(s)
\]
for almost every $s$. For the complementary phase the same holds on a bounded set with $L+\sup q$. If $x$ lies in the measure support of $E$ then $f(s)>0$ for every $s>0$. For $r\le1$ small enough that the removals are admissible and $Lr$ is small, either $f(r)>m(B_r)/2$ or \eqref{rel} for $E\cap B_s(x)$ and $0<s<r$ implies
\[
 c m(B_r)^{1/N}f(s)^{1-1/N}/r\le2 f'(s)+Lf(s).
\]
Absorb the last term using $f(s)\le m(B_r)$; integrate the derivative of $f^{1/N}$. Thus $f(r)\ge c'm(B_r)$, uniformly in $x$ at admissible radii. On fixed compact sets the same holds for both phases at uniform small radii: the measure of small balls tends uniformly to zero there by compactness and non-atomicity.

For $F(R)=m(E\setminus B_R(o))$, outer truncation gives $-F'(R)\ge(\lambda R-L)F(R)$ at almost every sufficiently large $R$. Hence $F(R)\le C\exp(-\lambda R^2/2+LR)$. At a support point $x$ far from $o$, removal in a fixed small ball is admissible by this tail estimate. The density bound and volume comparison against a ball centered at $x$ containing $B_1(o)$ yield $m(E\cap B_{r_0}(x))\ge c\exp(-C d(o,x))$. These two bounds preclude unbounded support. On the compact common boundary $Z=\supp(\one_E m)\cap\supp(\one_{E^c}m)$ both density bounds hold, so $m(Z)=0$ by differentiation, and $E$ has the open representative $X\setminus\supp(\one_{E^c}m)$. At $x\in Z$, \eqref{rel} gives $m(B_r(x))\le CrP(E;B_{\Lambda r}(x))$. A maximal separated net of $Z$ has bounded overlap for these dilates, hence
\begin{equation}\label{tube}
 m(\{d(\cdot,Z)<r\})\le C_Er\quad(0<r<r_E).
\end{equation}
For larger $r$, volume comparison gives the bound $C_E r e^{C_E r}$ after enlarging $C_E$.

We record the additional boundary estimate needed when removing confinement. If $\varphi_0$ touches $I$ below at $v_*$, subtract $(w-v_*)^4$ to give strict contact on $J$. Minimize the functional for $q_j=\lambda_j d(o,\cdot)$, $\lambda_j\downarrow0$. Once continuity of $I$ has been established, comparison at $v_*$ and strict contact give $v_j\to v_*$, $A_j\to I(v_*)$, $B_j=\int_{E_j}q_j\dd m\to0$. Set $b_j(s)=m(E_j\cap\{q_j>s\})$; for $s>\delta>0$ removals are admissible for large $j$ since $b_j(s)\le B_j/\delta$. Truncating at radius $s/\lambda_j$ gives $P(E_j;\{q_j>s\})\le-\lambda_j b_j'(s)+L b_j(s)$ almost everywhere. Since $b_j$ is nonincreasing, its ordinary derivative satisfies $\int_\delta^\infty(-b_j'(s))\dd s\le b_j(\delta)\le v_j$; a possible singular decreasing part only increases the total decrease. Layer integration gives $\int_\delta^\infty b_j(s)\dd s\le B_j$. Splitting the layer integral of the boundary potential at $\delta$ therefore yields
\begin{equation}\label{qsmall}
 \int q_j\dd P_{E_j}\le\delta A_j+\lambda_j v_j+L B_j\longrightarrow0
 \quad\text{as }j\to\infty\text{ and then }\delta\downarrow0.
\end{equation}
\end{proof}

\section{The Gaussian distribution of heat-flow levels}\label{sec:gauss}
For the confined sets constructed in Proposition~\ref{prop:confine}, the Gaussian transition across the boundary can be recovered from the heat content and gradient contraction. We use $s$ as a heat-flow level parameter in this section.
\begin{proposition}[Gaussian heat-level asymptotics]\label{prop:gauss}
For such a set $E$ the heat-flow superlevel volumes obey \eqref{gauss} in every finite $L^{p_0}(0,1)$ for the stated weights. The gradient integrals converge as in \eqref{F0}.
\end{proposition}
\begin{proof}
Use the Markov heat flow $P_t=e^{t\Delta}$, $u=u_t=P_t\one_E$, $g=|\nabla u|$. Let $z=\Phi^{-1}$ for the standard Gaussian distribution function, $\J(s)=\Phi'(z(s))$; $z'=1/\J$, $\J'=-z$, $\J''=-1/\J$. For $\zeta=1$ or any nonnegative Lipschitz weight set $M_{t,\zeta}(s)=\int_{u_t>s}\zeta\dd m$, $v_\zeta=\int_E\zeta\dd m$, $A_\zeta=\int\zeta\dd P_E$. We claim, for each finite $p_0\ge1$,
\begin{equation}\label{gauss}
 (M_{t,\zeta}-v_\zeta)/\sqrt{2t}\ \longrightarrow -A_\zeta z
 \qquad\text{in } L^{p_0}(0,1).
\end{equation}
We use the first-order gradient contraction, its BV extension, Gaussian heat-kernel tails and the heat-content asymptotic of \cite{BV}. First $\sqrt{b(t)}g\le\J(u_t)$ for $b(t)=2\int_0^t e^{2Kr}\dd r$. For $f=\delta+(1-2\delta)\one_E$, $\tilde u=P_{t-r}f$, $\Psi=P_r\J(\tilde u)$, differentiation gives
\[
 -\Psi'=P_r(|\nabla\tilde u|^2/\J(\tilde u))\ge(P_r|\nabla\tilde u|)^2/\Psi
 \ge e^{2Kr}|\nabla P_t f|^2/\Psi.
\]
Integrate the inequality for $\Psi^2$, discard its nonnegative terminal value, then let $\delta\downarrow0$. Calculations are on interior positive times with data shifted by the constant background for the $L^2$ generator, then continued to the endpoints by strong convergence.

For continuous $0\le\zeta\le1$ let $\nu_{t,\zeta}$ be the pushforward by $u_t$ of $\zeta u_t(1-u_t)m/\sqrt{2t}$. The heat content $\int_E(1-P_{s}\one_E)\dd m=\sqrt{s/\pi}\,A+o(\sqrt{s})$, self-adjointness and conservation give $\nu_{t,1}([0,1])\to A/\sqrt\pi$ (use $s=2t$). Test on $h\ge0$ continuous and supported inside $(0,1)$. Coarea and the inverse gradient bound imply
\[
 \int h\dd\nu_{t,\zeta}\ge
 \sqrt{b(t)/(2t)}\int_0^1 h(s)\frac{s(1-s)}{\J(s)}
      \int\zeta\dd P_{\{u_t>s\}}\dd s .
\]
For each fixed $s\in(0,1)$ the sets converge in $L^1$ to $E$ by $u_t\to\one_E$ in $L^1$. Lower semicontinuity and Fatou give the limiting lower bound with $A_\zeta$ instead of the inner integral. Its mass factor is
\[
 \int_0^1\frac{s(1-s)}{\J(s)}\dd s
 =\int_{\mathbb R}\Phi(y)(1-\Phi(y))\dd y
 =\mathbb E[(Z_2-Z_1)_+]=1/\sqrt\pi
\]
for independent standard normals $Z_1,Z_2$. The two lower bounds for $\zeta$ and $1-\zeta$ exhaust the total. Thus $\nu_{t,\zeta}\rightharpoonup A_\zeta s(1-s)\dd s/\J(s)$ without endpoint atoms. Likewise, coarea lower semicontinuity and $\int g\dd m\le e^{-Kt}A$ give
\begin{equation}\label{F0}
 \int w(u)g\dd m\to A\int_0^1w(s)\dd s \qquad(w\in C[0,1]).
\end{equation}
Apply measure convergence to $(\one_{a>s}-a)/(a(1-a))$, bounded for fixed $s$ with its endpoint limits and with sole interior discontinuity outside any atom. The limiting integral equals $-A_\zeta z(s)$ by differentiation and symmetry about $1/2$. Moreover
\[
 \left|\int\zeta(u_t-\one_E)\dd m\right|\le\Lip(\zeta)A\int_0^t e^{-Kr}\dd r
\]
by the weak heat equation and gradient contraction; truncate spatially, then truncate the value of an unbounded nonnegative weight and pass to the limit. This proves pointwise convergence for bounded Lipschitz weights. For $W(s)=\sqrt{\log(C/\min(s,1-s))}$ the symmetric difference of $\{u_t>s\}$ and $E$ lies modulo null sets within distance $C\sqrt t\,W(s)$ of $Z$: in a ball of a single phase the contribution of the other phase is bounded by the Gaussian kernel tail. A path between the two open phases meets $Z$. For each fixed $s$ one can thus truncate the weight outside a fixed bounded neighborhood without affecting the volume difference for small $t$. By \eqref{tube}, boundedness of $E$, and at-most-linear growth of $\zeta$, the left side of \eqref{gauss} in absolute value is bounded by $C W(s)(1+W(s))e^{CW(s)}$ for $t\le1$. This is in every finite $L^{p_0}$, proving \eqref{gauss}. In particular writing $M_t=M_{t,1}$ gives $\int_0^1(M_t-v)\dd s=0$ and $\int_0^1(M_t-v)^2\dd s=2tA^2+o(t)$.
\end{proof}
\section{The transverse trace in the heat dissipation}\label{sec:diss}
\begin{proposition}[Transverse trace dissipation]\label{prop:diss}
With the quantities below, \eqref{diss} holds for nonnegative $f\in C^2[0,1]$. If $D(t)=O(t)$ then for smooth $w$ the signed estimate \eqref{signed} holds.
\end{proposition}
\begin{proof}
Set $H=\Hess u$, $e=\nabla u/g$ and $T=\Delta u-H(e,e)$ where $g>0$; transverse quotients below are assigned zero on $g=0$. Put $F_f(t)=\int f(u)g\dd m$, $D(t)=e^{-Kt}A-F_1(t)$, $\D(t)=\int_{g>0}T^2/g\dd m$. For nonnegative $f\in C^2[0,1]$ and $0<a<b$ we prove
\begin{equation}\label{diss}
 e^{Kb}F_f(b)-e^{Ka}F_f(a)\le\int_a^b e^{Kr}
 \left[\int f'(u)gT\dd m-\frac1{N-1}\int f(u)T^2/g\dd m\right]\dd r .
\end{equation}
Let $h=(g^2+\epsilon^2)^{1/2}$ and differentiate $\int f(u)(h-\epsilon)\dd m$. On compact positive-time intervals the heat regularization has bounded $L^2$ generator powers, is differentiable in $W^{1,2}$, has $\Delta u\in W^{1,2}$ and $H\in L^2$. The remainder for the linearization of the regularized norm is bounded in $L^1$ by $C\|\nabla u_{t+s}-\nabla u_t\|_2^2/\epsilon$; $h-\epsilon\le g$. The derivative equals
\[
 \int f'(u)(h-\epsilon)\Delta u\dd m+
 \int (f(u)/h)\langle\nabla u,\nabla\Delta u\rangle\dd m .
\]
Use Han's improved Bochner inequality \cite{Han} and $\nabla g^2=2H(\nabla u,\cdot)$. With $k$ the local dimension and $Q=(\Delta u-\tr H)^2/(N-k)$, set $Q=0$ on $k=N$, where the trace equals $\Delta u$. An upper bound for the derivative is
\[
 \int f'(u)((h-\epsilon)\Delta u-\langle\nabla u,\nabla h\rangle)\dd m+
 \int (f(u)/h)(|\nabla h|^2-Kg^2-|H|^2-Q)\dd m .
\]
Indeed integration of $\tfrac12\boldsymbol\Delta g^2$ against $f(u)/h$ produces $-f'\langle\nabla u,\nabla h\rangle+ f|\nabla h|^2/h$. One may first cut off at radii $R,2R$ with slope $C/R$; local bounded $W^{1,2}$ weights can be approximated by their positive short-time heat flows, passing by strong $W^{1,2}$ convergence for the weak Laplacian pairing and Fatou for nonnegative terms. The cutoff remainder is bounded by $C\|f\|_\infty\int|\nabla h|\dd m/R$, finite for fixed $\epsilon$ since $|\nabla h|\le g|H|/\epsilon$.

In a frame beginning with $e$, $|\nabla h|^2\le|H(e,\cdot)|^2$. Consequently $|H|^2-|\nabla h|^2+Q\ge\sum_{i=2}^k H_{ii}^2+Q\ge T^2/(N-1)$ by Cauchy--Schwarz with $k-1$ unit weights and one weight $N-k$; omit the last weight if zero. When $k=1$, the transverse sum is empty and $Q=(\Delta u-H_{11})^2/(N-1)=T^2/(N-1)$, yielding the same bound directly. Here $N\ge2$. On $g=0$, $\nabla h=0$. Multiply by $e^{Kr}$ and integrate in time. The curvature remainder $K f(u)(h-\epsilon-g^2/h)$ tends to zero and is dominated by $2|K|\|f\|_\infty g$. Use domination by $Cg(|\Delta u|+|H|)$ in the $f'$ term, Fatou in the nonnegative transverse term, and $h-\epsilon\le g$ at the endpoints. This proves \eqref{diss}.

With $f=1$, \eqref{F0} and \eqref{diss} give $\int_0^t e^{Kr}\D(r)\dd r\le(N-1)e^{Kt}D(t)$. Assume that $D(t)=O(t)$, as verified in Section~\ref{sec:contact} for the confined minimizers, and define
\[
 L_w(t)=\int_0^t e^{Kr}\int w'(u)gT\dd m\dd r.
\]
This converges absolutely: $\int g^3\dd m\le CA/r$ by the inverse gradient bound, and space--time Cauchy--Schwarz on $[\tau/2,\tau]$ bounds the integral of $|gT|$ there by $C\sqrt\tau$. Sum over dyadic intervals. Apply \eqref{diss} separately to the nonnegative functions $\|w\|_\infty\pm w$, discard the nonpositive transverse terms and let the initial time decrease to zero using \eqref{F0}. The resulting two inequalities give
\begin{equation}\label{signed}
 |e^{Kt}F_w(t)-A\int_0^1w(s)\dd s-L_w(t)|\le\|w\|_\infty e^{Kt}D(t).
\end{equation}
\end{proof}

\section{Contact comparison and the removal of confinement}\label{sec:contact}
The Gaussian first variation and the dissipation estimate now give the differential comparison at a lower contact of the confined profile.
\begin{lemma}[Confined contact inequality]\label{lem:contact}
For the lower tests at the positive-perimeter confined minimizers of Proposition~\ref{prop:confine}, the estimate \eqref{contact} holds.
\end{lemma}
\begin{proof}
Extend the contact test smoothly to be bounded with bounded first three derivatives on $[0,\infty)$, retaining the global minimizing property. To do so, choose a constant smaller than both $\inf_J\varphi$ and $\varphi(v)-A-v_q$, and use a smooth convex interpolation down to this constant outside a neighborhood of $v$ inside $J$. Then minimality on all volumes follows from the original minimality on $J$ and nonnegativity of the energy elsewhere. Define
\[
 R_t(s)=P(\{u_t>s\})-A+M_{t,q}(s)-v_q-\varphi(M_t(s))+\varphi(v)\ge0 .
\]
Integrate in $s$; coarea, the zero mean of $M_t-v$, its variance asymptotic and its $L^3$ estimate give
\[
 \int_0^1R_t=F_1(t)-A+\int q(u_t-\one_E)\dd m-t\varphi''(v)A^2+o(t).
\]
The potential term is bounded by $\lambda At+o(t)$, hence $0\le D(t)\le t[(\lambda-K)A-\varphi''(v)A^2]+o(t)$ and $\int R_t=O(t)$. For smooth $w$ the integral of $wR_t$ is also $O(t)$, so \eqref{gauss}, coarea and first-order Taylor expansion yield
\[
 F_w(t)-A\int_0^1w(s)\dd s=-\sqrt{2t}\,\beta C_w+o(\sqrt t),
 \qquad \beta=A\varphi'(v)-A_q,\quad C_w=\int_0^1 wz=\int_0^1w'\J .
\]
The second identity uses $\J'=-z$ and zero endpoint values. Equation \eqref{signed} transfers the expansion to $L_w$. Integrating by parts in $r$ yields
\[
 \int_0^t\sqrt{2r}\dd L_w(r)=\sqrt{2t}L_w(t)-\int_0^t L_w(r)/\sqrt{2r}\dd r=-t \beta C_w+o(t).
\]
Choose $w'=\chi/\J$, $0\le\chi\le1$ smooth and compactly supported in $(0,1)$. The square of the left side is at most
\[
 \left(\int_0^t e^{Kr}\D(r)\dd r\right)
 \left(\int_0^t 2re^{Kr}\int (w'(u))^2g^3\dd m\dd r\right)
 \le (N-1)e^{Kt}D(t)\, A\int_0^t 2r/b(r)\dd r ,
\]
since $|w'(u)|g\le 1/\sqrt{b(r)}$. First divide by $t^2$ and let $t\downarrow0$, then take $\int\chi\uparrow1$. Combining with the upper estimate for $D$ gives
\begin{equation}\label{contact}
 -A\varphi''(v)\ge K-\lambda+\frac{(\varphi'(v)-A_q/A)^2}{N-1}.
\end{equation}
The same argument on a compact space holds for an arbitrary Lipschitz potential with $\lambda=\Lip(q)$, after an additive constant makes it nonnegative; both the test slope and boundary mean shift by that constant.
\end{proof}

\subsection{Continuity and removal of the confining potential}
Where $I\ge a>0$ on a compact interval, every lower test of $I_q$ for $\lambda\le1$ has $\varphi''\le(1+|K|)/a$ by \eqref{contact}. A finite lower semicontinuous function all of whose lower tests have nonpositive second derivative is concave: if it falls below a chord, add to the chord a small positive-curvature quadratic vanishing at the endpoints, then translate downward to first interior contact. Apply this after subtracting the quadratic of curvature $(1+|K|)/a$. Passing to the decreasing pointwise limit gives semiconcavity of $I$ there. In the case of positive unit-ball lower bound this proves continuity throughout. Otherwise the annular estimate already proves continuity; in either case apply this same local argument on the positive set. 

Now \eqref{qsmall} applies at each positive value. Take the limit in \eqref{contact} using $A_j\to I(v_*)>0$ and $A_{q_j}\to0$. 

At a zero of $I$ the unit-ball infimum must be zero and the global slope bound controls $|\varphi'|$ by $\sqrt{-(N-1)K}$. Approximation below by a quadratic Taylor polynomial with arbitrarily small subtracted curvature gives the stated inequality for $C^2$ tests.

\subsection{Distributional inequalities}
On $\{I>0\}$ the positive $1/p$ power of any lower test of $I^p$ near contact is a lower test of $I$. Differentiation and $p-1=1/(N-1)$ cancel the slope square, leaving the curvature bound $-Kp I^{p-2}$. Subtract a second primitive of this continuous upper bound and apply the chord criterion to get the distributional conclusion. 

Positive $K$ implies compactness and $I>0$, and if $K=0$ and $I$ vanishes the global Lipschitz bound forces $I\equiv0$. For $K<0$ with zeros, decompose the positive set into countably many interval components. At each interior endpoint $a$, global Lipschitz continuity gives $I^p(v)=O(|v-a|^p)$. Multiply a nonnegative compactly supported smooth test $\eta$ by a smooth cutoff $\chi_\tau$ vanishing within $\tau$ of that endpoint, equal to one beyond $2\tau$, and with derivatives of orders $j=1,2$ bounded by $C\tau^{-j}$. On the one-sided transition interval of length $\tau$, $I^p=O(\tau^p)$ and the extra terms $2\eta'\chi_\tau'+\eta\chi_\tau''$ are $O(\tau^{-2})$. Their integrated error is therefore $O(\tau^{p-1})\to0$ since $p-1=1/(N-1)>0$, while the removed original integral over the endpoint neighborhood has size $O(\tau^{p+1})$. The nonnegative right integrals only decrease under cutting off. Take limits on each interval separately before summing; the left side is absolutely summable and vanishes on the remaining zero set. This proves Corollary~\ref{power}, including the case of extended integrals. If $|\{I<s\}\cap J|\le C_J s^b$ with $b>2-p$ for small $s$, dyadic summation gives the required local integrability.

On the positive set, semiconcavity implies that $I''$ has nonpositive singular part, $I'$ is locally BV and $I$ has a second-order Taylor expansion almost everywhere. A quadratic lower test with slightly reduced curvature gives the bound on its absolutely continuous density. The BV product formula $(I^2/2)''=I I''+|I'|^2$ proves the asserted derivative bound there. If there are zeros, its right side is nonnegative since $K\le0$ and $N\ge2$; the preceding cutoff proof applies with vanishing order two. This completes Theorem~\ref{thm}.

\section{Two weighted lines}\label{sec:lines}
On $\mathbb R$ with density $e^{-V(x)}$, the smooth weighted curvature condition is $V''-(V')^2/(N-1)\ge K$. \par\noindent\emph{Example 1 (Exponential density).} For fixed $K<0$, set $c=\sqrt{-(N-1)K}$ and $V(x)=-cx$. Left half-lines have perimeter $c$ times their mass. Conversely the perimeter dual inequality with the unit vector field times cutoffs $0\le\chi_R\le1$, $|\chi_R'|\le2/R$, gives $P(E)\ge\int_E(c\chi_R+\chi_R')\dd m\to c m(E)$. Thus $I(v)=cv$, with equality in both distributional estimates and the slope bound. \par\noindent\emph{Example 2 (Polynomial-tail density).} Take $V=\tfrac12\log(1+a^2x^2)$ with $0<2a^2\le-K$. For $y=a^2x^2$ the curvature equals $a^2(1-(1+1/(N-1))y)/(1+y)^2\ge-2a^2$. The positive tail has infinite mass, so it has intervals $(R,b_R)$ of any prescribed mass and perimeter at most $2/\sqrt{1+a^2R^2}$. Consequently $I\equiv0$; for $N>2$ the negative power $I^{p-2}$ is nowhere locally integrable, whereas the quadratic comparison in Theorem~\ref{thm} remains valid (with right side $-K\ge0$).
\section*{Declaration of AI assistance}
OpenAI's ChatGPT was used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}